\documentclass[11pt]{article}
\usepackage[T1]{fontenc}\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[hmargin=1in,vmargin=0.87in]{geometry}
\usepackage{graphicx}
\makeatletter\newcommand{\tablecaption}{\def\@captype{table}\caption}\makeatother
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{xcolor}
\pdfinfoomitdate=1\pdftrailerid{}\pdfsuppressptexinfo=15
\hypersetup{pdftitle={Selecting two Laplace eigenspaces with uniform nonlinear Gaussian probes},pdfauthor={Mark Gladden - Astra models}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}\newcommand{\vol}{\mathrm{vol}}\newcommand{\prob}{\mathcal P}
\newcommand{\spec}{\operatorname{spec}}\DeclareMathOperator{\Law}{Law}
\title{Selecting two Laplace eigenspaces\\with uniform nonlinear Gaussian probes}
\author{Mark Gladden -- Astra models\\[2pt]\small EQP AI}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Can a probe that measures field values but forgets their locations distinguish spectral modes? On a smooth closed connected surface of area one, consider a scalar Gaussian field of covariance $(m^2+\Delta)^{-2}$. Its partition functions for every positive mass and every bounded continuous nonnegative uniform potential determine the law of the spatial value histogram of a Gaussian field supported on any two Laplace eigenspaces, with arbitrary positive variances. The eigenspaces need not be adjacent. A uniform quadratic tilt supplies a second spectral parameter; continuation of characteristic moments, not Gaussian measures, separates the two selected poles. For simple eigenvalues we recover the joint spatial distribution of the two normalized eigenfunctions up to independent signs. Additional asymmetry and dense singleton-extremum hypotheses imply isometry. The claims concern exact data: no stable continuation, complete multiplication tensor, or unconditional geometric rigidity is asserted.
\end{abstract}

\section{The observation and its spectral content}
Let $(M,g)$ be a smooth, closed, connected Riemannian surface with its Riemannian area measure $v$ and $\vol_g(M)=1$. Use the nonnegative Laplacian $\Delta$. Write $\lambda$ for a distinct eigenvalue, $d_\lambda$ for its multiplicity, and $P_\lambda(x,y)$ for the kernel of its orthogonal projector in $L^2(v)$. For $m>0$ let $\phi_m$ be the centered real Gaussian field of covariance $(m^2+\Delta)^{-2}$. We observe the numbers
\begin{equation}
 Z(m,U)=\E\exp\!\left[-\int_M U(\phi_m(x))\dd v(x)\right],
 \qquad U\in C_b(\R),\quad U\geq 0.                         \label{obs}
\end{equation}
The potential is identical at every spatial point. There is no source at a prescribed location, labelled set of points, independently varied mass per mode, or simultaneous observation of two fields. For a function $f$ write $\nu_f=f_*v$; this probability measure is its \emph{histogram}. For a random field it is a random probability measure. Its law contains more than the average one-point distribution: two draws from the same histogram sample two locations in the \emph{same realization}.

\begin{theorem}[Virtual two-block field]\label{main}
The data \eqref{obs} determine the spectrum with multiplicities. For distinct eigenvalues $a,b$ and every $A,B>0$ they determine $\Law(\nu_f)$ for the centered Gaussian field with covariance $A P_a+B P_b$. This conclusion is independent of the multiplicities and of bases within the two eigenspaces.
\end{theorem}
\begin{theorem}[Pairs of simple modes]\label{simple}
If $a,b$ are simple, the same data determine $(e_a,e_b)_*v$ for real unit eigenfunctions, up to independent reversals of the two coordinates. This is a pair-by-pair statement. Without further hypotheses we assert no simultaneous choice of signs across pairs.
\end{theorem}

Quadratic Gaussian observables have a well-known spectral content. Dang studies Wick squares of the Gaussian free field and associated rigidity questions \cite{dang}; our covariance is smoother and the observable is a nonlinear random histogram. The determinant calculation below recovers eigenvalues but does not give the spatial information in Theorem~\ref{simple}. Panaretos studied random planar projections of three-dimensional densities at unobserved orientations \cite{panaretos}. The inversion here uses separate control of two Gaussian variances, rather than a labelled view or an arbitrary-dimensional orientation recovery theorem. Interactions among eigenmodes were used to distinguish isospectral examples by Rabadán and Shiu \cite{rs}. Schaefer\textquoteright s reconstruction starts from spectral multiplication data \cite{schaefer}. The distinction matters: for general joint laws, pair marginals do not determine triple integrals. We do not claim a corresponding counterexample realized by Laplace eigenfunctions. Our geometric conclusion in Section~\ref{rig} instead uses an explicit extra hypothesis about extrema.

\begin{figure}[tbhp]
\centering\includegraphics[width=\linewidth]{figures/probe-to-pair.pdf}
\caption{The route from the observed probe to the virtual pair. The first two boxes concern ordinary probability laws. The final arrow continues only the scalar characteristic moments and takes a limit; it does not continue a Gaussian law.}\label{fig:route}
\end{figure}

\section{What can be obtained before continuation?}
Put $z=m^2$. The local spectral function bound in dimension two gives
$\sum_{\lambda\le R}P_\lambda(x,x)\le C(1+R)$ uniformly in $x$ \cite{hormander}. In particular $(z+\Delta)^{-2}$ is trace class, so a Gaussian random variable in real $L^2(v)$ with this covariance is well defined. Spatial integration and the histogram do not depend on the chosen representative modulo null sets. The map $f\mapsto \nu_f$ is measurable: convergence in $L^2$ implies convergence in measure and hence convergence of integrals against bounded continuous tests.

The three steps are summarized in Figure~\ref{fig:route}. For fixed $m$, \eqref{obs} evaluated on $\sum_{i=1}^n c_i U_i$ for nonnegative $c_i$ is the joint Laplace transform of $(\int U_i\dd\nu_{\phi_m})_{i\le n}$. This recovers their joint distribution, not just the means of separate tests. A countable bounded nonnegative convergence-determining family generates the Borel structure of $\prob(\R)$ with its weak topology; hence \eqref{obs} determines the law of the entire random measure. In particular $N=\int u^2\dd\nu_{\phi_m}(u)$ is available jointly with that measure by monotone truncation, even though the quadratic function is not an allowed input in \eqref{obs}.

In a real orthonormal eigenbasis, $N$ is the sum of squares of independent normal coordinates with variances $(z+\lambda)^{-2}$. For $s\ge0$ its Laplace transform gives
\begin{equation}
  \bigl(\E e^{-sN/2}\bigr)^{-2}
       =\prod_{\lambda}\bigl(1+s/(z+\lambda)^2\bigr)^{d_\lambda}.
                                                               \label{det}
\end{equation}
The trace bound gives locally uniform convergence of the product to an entire function in $s$. Zeros $-(z+\lambda)^2$ and their orders identify all eigenvalues and multiplicities at any one known $z>0$.

Reweight the histogram law by $e^{-sN/2}/\E e^{-sN/2}$. The independent coordinates remain centered Gaussian, now with precisions $(z+\lambda)^2+s$ (first check finite coordinate marginals; the remaining factors cancel in the normalization). Introduce
\[
 q_{\alpha,\beta}(\lambda)=\lambda^2+\alpha\lambda+\beta,\qquad
 \alpha=2z,\quad\beta=z^2+s,\qquad
 K_{\alpha,\beta}(x,y)=\sum_\lambda P_\lambda(x,y)/q_{\alpha,\beta}(\lambda).
\]
Varying both $z>0$ and $s>0$ ranges over the real open set $\alpha>0$, $\beta>\alpha^2/4$. The normalized tilt uses the same field histogram; it is not an extra observable.

For $k\ge1$, $t\in\R^k$ and $\widehat\nu(t)=\int e^{itu}\dd\nu(u)$ consider
\begin{align}
 \Phi_k(\alpha,\beta;t)
 &=\E_{\alpha,\beta}\prod_{j=1}^k\widehat\nu(t_j) \nonumber\\
 &=\int_{M^k}\exp\!\left[-\tfrac12\sum_{r,s=1}^k
        t_rt_s K_{\alpha,\beta}(x_r,x_s)\right]\dd v^k(x).
                                                               \label{Phi}
\end{align}
The second line is the Gaussian characteristic function conditional on the independently uniform spatial sample. Equivalently take finite mode truncations: the fields converge in mean square in $L^2(v)$, their histogram Fourier transforms converge in mean, and the kernels converge uniformly by the estimate below. Thus point evaluation of a chosen $L^2$ representative is not a hidden regularity assumption.

\section{Continuing characteristic moments and selecting two poles}
Remove the lines where a spectral denominator vanishes:
\[
 \Omega=\{(\alpha,\beta)\in\C^2:\ q_{\alpha,\beta}(\lambda)\ne0
                \text{ for every }\lambda\in\spec\Delta\}.
\]
They are locally finite, since $\lambda^2$ dominates $\alpha\lambda+\beta$ for large $\lambda$ on bounded coefficient sets. The complement is connected: the complex affine line through two different points of $\Omega$ is not contained in a removed line; on a bounded portion one detours around only finitely many intersections.

For a compact subset of $\Omega$ there is $c>0$ such that $|q_{\alpha,\beta}(\lambda)|\ge c(1+\lambda)^2$ on that subset for every spectral value. The local spectral bound implies, by dyadic summation, uniformly in $x$,
\[
 \sum_{\lambda>R}\frac{P_\lambda(x,x)}{(1+\lambda)^2}=O(R^{-1})
 \qquad (R\ge1).
\]
Cauchy--Schwarz on the individual eigenfunctions gives the same bound for the weighted absolute off-diagonal tail. Consequently the kernel series converges absolutely and uniformly in $(x,y)$, locally uniformly on $\Omega$. It is holomorphic in the coefficients there. The second line of \eqref{Phi} is likewise holomorphic: the exponent is uniformly bounded on each parameter compact for fixed $k,t$. Its values on the real physical set uniquely specify it throughout $\Omega$, by applying one-variable uniqueness successively on a real rectangle and then analytic continuation on the connected domain. In particular, two surfaces with the same observations have the same spectrum by \eqref{det}, hence the same domain $\Omega$ and the same continuation for each $k,t$. This is uniqueness from exact data: one continues a scalar characteristic-moment integral, \emph{not} a Gaussian probability measure or an arbitrary potential $U$.

\begin{proof}[Proof of Theorem~\ref{main}]
It remains to identify the virtual law. Order the selected eigenvalues as $a<b$ and let
\begin{equation}
  \ell(\lambda)=\frac{b-\lambda}{(b-a)A}+
                \frac{\lambda-a}{(b-a)B},\qquad
  q_\epsilon(\lambda)=(\lambda-a)(\lambda-b)+\epsilon\ell(\lambda).
                                                               \label{pencil}
\end{equation}
It is a monic quadratic, hence lies in the same two-parameter family. The multipliers $\epsilon/q_\epsilon(a)$ and $\epsilon/q_\epsilon(b)$ are exactly $A$ and $B$. For all other spectral values the unperturbed quadratic is nonzero. On the finitely many low values this remains true uniformly for small $\epsilon>0$, while the tail obeys a quadratic lower bound independent of $\epsilon$. Thus the corresponding parameters belong to $\Omega$ and the same kernel estimate gives
\begin{equation}
   \epsilon K_\epsilon(x,y)=A P_a(x,y)+B P_b(x,y)+O(\epsilon)
                                                               \label{kernel}
\end{equation}
uniformly on $M^2$. If $a<\lambda<b$ for some eigenvalue, $q_\epsilon(\lambda)<0$ for small $\epsilon$. There is then no physical Gaussian at those parameters. For each fixed $\epsilon$, use the already determined continuation with frequency vector $\sqrt{\epsilon}\,t$. Its exponent contains $\epsilon K_\epsilon$, so \eqref{kernel} gives uniform convergence of its integrand to the characteristic-function integrand of the claimed positive finite-rank field. No probability interpretation is needed before the limit.

Finally these limiting moments specify its random histogram, rather than only its mean. Include both $t$ and $-t$ and repeat frequencies to obtain all mixed polynomial moments in the real and imaginary parts of finitely many Fourier coordinates. The coordinates lie in a product of closed unit discs, where polynomials determine probability measures. Fourier transforms on rational frequencies separate probability measures on $\R$ by continuity and uniqueness, and this countable continuous separating family generates the Borel structure on $\prob(\R)$. This proves the assertion, including nonadjacent blocks. To pass to one block, couple the fields as $\sqrt{A}\,f_a+\sqrt{B}\,f_b$ with fixed independent standard Gaussians in the two eigenspaces. As $B\downarrow0$ the fields converge in $L^2(v)$ almost surely, so their histograms converge weakly almost surely.
\end{proof}
The uniform error in \eqref{kernel} is an endpoint limit for a specified spectrum and surface, not a bound on the recovery error from noisy measurements of \eqref{obs}.

\section{Removing the unobserved Gaussian coefficients}
For a compactly supported probability measure $\mu$ on $\R^2$, let $H_\mu(r,s)$ be its pushforward by $(x,y)\mapsto rx+sy$. This is the complete one-dimensional projected measure, not just a sample from it.
\begin{lemma}\label{sign}
Let $X_A$ and $Y_B$ be independent centered normals with respective variances $A$ and $B$. Knowing the law of $H_\mu(X_A,Y_B)$ for all $A,B>0$ identifies $\mu$ up to independent coordinate signs.
\end{lemma}
\begin{proof}
Suppose $\mu'$ gives the same observations. For a bounded continuous $F$ on $\prob(\R)$ define
\[
 h_\mu(r,s)=\tfrac14\sum_{\sigma,\tau=\pm1}F(H_\mu(\sigma r,\tau s))
 \qquad(r,s>0).
\]
Averaging against the two Gaussian densities shows that $h_\mu-h_{\mu'}$ has zero integral against $e^{-ur^2-vs^2}$ over the positive quadrant for all $u,v>0$. Substitution $R=r^2,S=s^2$ gives a double Laplace transform with weight $1/(4\sqrt{RS})$. Uniqueness (equivalently, tilt by $e^{-R-S}$ to obtain a finite signed measure and use Laplace uniqueness) yields equality almost everywhere. Continuity yields equality everywhere. This holds for every $F$, so at each positive direction the two averages of four point masses on $\prob(\R)$ agree, including multiplicities. In particular $H_{\mu'}(r,s)=H_\mu(\sigma r,\tau s)$ for at least one sign pair.

For each sign pair the directions where this equality holds form a relatively closed set by weak continuity. Four such sets cover the positive quadrant. If all had empty interior their open dense complements would have dense intersection, a contradiction. Hence one fixed sign pair works on a nonempty open subset. On it, evaluating the projected characteristic functions at frequency one gives $\widehat{\mu'}(r,s)=\widehat\mu(\sigma r,\tau s)$ with fixed signs. Compact support makes both sides real analytic on $\R^2$. Equality extends globally, and Fourier uniqueness identifies the measures up to those fixed signs. Conversely, reflecting either coordinate cannot change the observations, because the coefficient normals are independent and symmetric.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{simple}]
The two-mode field is exactly $X_A e_a+Y_B e_b$, with its coefficients hidden. Its histogram is $H_\mu(X_A,Y_B)$ for $\mu=(e_a,e_b)_*v$. Eigenfunctions are smooth on the compact surface, so Lemma~\ref{sign} applies. For one simple mode, its random histogram divided in value scale by its observed root second moment is the histogram of either $e_a$ or $-e_a$, almost surely. This also identifies the marginal up to reflection.
\end{proof}

\section{When do pairs determine the surface?}\label{rig}
\begin{corollary}[Conditional isometry]\label{conditional}
Suppose $M$ has simple spectrum, each nonconstant real unit eigenfunction has value distribution different from its reflection, and the points that are unique global maximizers or minimizers of individual nonconstant eigenfunctions are dense in $M$. If a smooth closed connected area-one surface $N$ has the same data \eqref{obs}, it is isometric to $M$.
\end{corollary}
\begin{proof}
Orient each nonconstant mode by requiring its first nonzero odd spatial moment to be positive. Such a moment exists by compact support and reflection asymmetry. Orient the constant mode positively. Then the pair distribution supplied by Theorem~\ref{simple} is unambiguously oriented on both surfaces, since changing the sign of a nonconstant coordinate changes its marginal. Denote matched oriented eigenfunctions by $e_i,e'_i$.

If $p$ uniquely maximizes $\sigma e_i$ for $\sigma=\pm1$, then the probability proportional to $e^{T\sigma e_i}v$ tends weakly to $\delta_p$ as $T\to\infty$. Indeed outside a given neighborhood the continuous function is below its maximum by a positive gap, and a smaller neighborhood has positive volume and loses less than half that gap. Thus the pair and one-mode data give every coordinate
\[
 e_j(p)=\lim_{T\to\infty}\frac{\int_M e_j e^{T\sigma e_i}\dd v}
                                         {\int_M e^{T\sigma e_i}\dd v}.
\]
For $j=i$ the marginal suffices. On $N$ no uniqueness of the maximizer is assumed: take any weakly convergent subsequence of the tilted measures at integer $T\to\infty$, which exists by compactness. For each $j$ the integrals agree with those on $M$ before taking limits. Thus this one limit $\tau$ satisfies $\int e'_j\dd\tau=e_j(p)$ for every $j$. Spectral linear combinations are uniformly dense in continuous functions (apply the heat semigroup and its uniformly convergent positive-time spectral expansion); hence these moments already determine $\tau$.

Let $H_t$ be the heat kernel for $e^{-t\Delta}$. By uniform convergence at positive time,
\[
 \int_{N^2} H^N_t(x,y)\dd\tau(x)\dd\tau(y)
   =\sum_j e^{-t\lambda_j}e_j(p)^2=H^M_t(p,p).
\]
On a closed surface the short-time heat asymptotics give $4\pi tH_t(x,x)\to1$, and $4\pi t H_t(x,y)\to0$ for $x\ne y$, with a uniform bound by Cauchy--Schwarz and the uniform diagonal estimate \cite{mp,varadhan}. The scaled kernel converges pointwise to the diagonal indicator. Dominated convergence therefore gives $(\tau\otimes\tau)(\{x=y\})=\int\tau(\{x\})\dd\tau(x)=1$. The integrand is at most one, so $\tau$ puts unit mass on a single point. Write it as $\delta_{p'}$. Eigenfunctions separate points by the density just used, so this $p'$ is unique even if several extrema describe $p$.

For two such points $p,q$, the bilinear spectral expansion gives $H^M_t(p,q)=H^N_t(p',q')$ for every positive time. Varadhan's formula $d(p,q)^2=\lim_{t\downarrow0}-4t\log H_t(p,q)$ \cite{varadhan} makes the correspondence distance-preserving. From the dense set it extends isometrically to $M$ with closed image in $N$. Invariance of domain makes that image open, since both are surfaces; connectedness makes it all of $N$. The resulting metric isometry is a Riemannian isometry.
\end{proof}
The extra conditions in Corollary~\ref{conditional} are hypotheses, not conclusions about generic metrics. In particular, density of critical points is not density of \emph{singleton global} extrema. We do not exhibit a surface verified to satisfy all the hypotheses. Schaefer's multiplication-data theorem and diagonal variant \cite[Thm.~1 and Cor.~2]{schaefer} use different inputs. In a matched real eigenbasis, the latter requires agreement of products $(\int e_i^2 e_k)(\int e_j^2 e_k)$ and of $\int e_i^2e_j^2e_k^2$ for all indices, as well as density of the span of the squares. Even with oriented pairs the three-square integral for distinct indices is not a pair marginal. Our point-mass argument uses neither that integral nor density of the squares.

\section{Controls and limits of the reconstruction}
On the unit square torus use $L=\Delta/(4\pi^2)$ so its shell labels are $|n|^2$. Take $a=1,b=5$, $A=0.7,B=1.3$. Shells 2 and 4 have negative precision for all sufficiently small $\epsilon$. Figure~\ref{fig:torus} shows which shells survive. Table~\ref{control} compares the explicitly evaluated scaled kernel in \eqref{kernel}, using the pencil \eqref{pencil}, against its two-block endpoint; it does not attempt analytic continuation from measured data.

\begin{figure}[tbph]
\centering\includegraphics[width=.94\linewidth]{figures/torus-controls.pdf}
\caption{\textbf{A:} Selected torus shells (diamonds) retain their weights at $\epsilon=0.1$; shells 2 and 4 have negative multipliers. \textbf{B:} Grid error, sampled moment difference and cutoff change. Lines join computed values, not a fit or a stability estimate.}\label{fig:torus}
\end{figure}

We used a $256^2$ periodic grid with coordinate cutoffs 20, 40 and 80.
Both terms at $t=(0.4,-0.5,0.3,0.2)$ use the same 40,000 spatial quadruples: independent uniform integer coordinates $0,\ldots,255$ in one NumPy PCG64 array of shape $(40000,4,2)$, seed 20261025. Paired standard errors equal the sample standard deviation of signed integrand differences divided by $\sqrt{40000}$. At the smallest $\epsilon$, the cutoff-40 and cutoff-80 kernels differ by $3.52\times10^{-7}$ in grid supremum. These controls do not bound continuum or inversion errors.

\noindent\begin{minipage}{\linewidth}
\centering\small
\tablecaption{Cutoff-80 grid supremum, absolute paired mean, and standard error of the signed mean.}\label{control}
\medskip
\begin{tabular}{rccc}\toprule
$\epsilon$&Kernel error& $|\overline{\Delta\Phi_4}|$ &Paired standard error\\\midrule
$0.1$ & $0.23984449$ & $0.00241798$ & $1.60\times 10^{-5}$\\
$0.03$ & $0.06966480$ & $0.00067911$ & $4.50\times 10^{-6}$\\
$0.01$ & $0.02301024$ & $0.00022224$ & $1.47\times 10^{-6}$\\
$0.003$ & $0.00688108$ & $0.00006625$ & $4.39\times 10^{-7}$\\
$0.001$ & $0.00229161$ & $0.00002204$ & $1.46\times 10^{-7}$\\
$0.0003$ & $0.00068726$ & $0.00000661$ & $4.38\times 10^{-8}$\\
\bottomrule\end{tabular}
\end{minipage}\par\medskip

\newpage
Two controls clarify the limits of this argument. First, on $[-1,1]^3$ take densities $1+xyz/2$ and $1+P_2(x)P_2(y)P_2(z)/2$ relative to uniform probability, with $P_2(u)=(3u^2-1)/2$. Every pair has the uniform product law in both examples, since the missing factor has zero mean. Nonetheless $\E[xyz]=1/54$ in the first law and zero in the second. These are abstract probability laws, not eigenfunction tuples exhibited on two surfaces.

Second, take the actual nonconstant torus shells $s\in S=\{1,2,4,5\}$ and write $q_s=q_{\alpha,\beta}(s)$. For every quadratic $q$, its values at these shells satisfy $-q_1+2q_2-2q_4+q_5=0$: the weights annihilate $1,s,s^2$. Away from poles, division by $\prod_{s\in S}q_s$ gives
\[
 -\frac{1}{q_2q_4q_5}+\frac{2}{q_1q_4q_5}
 -\frac{2}{q_1q_2q_5}+\frac{1}{q_1q_2q_4}=0 .
\]
This four-shell identity is the circuit polynomial of the four quadratic evaluation coordinates \cite[Sec.~1 and Thm.~4]{ps}. Consequently not all coefficients of a triple reciprocal contraction can be recovered by separating rational functions of these two parameters. This is not a geometric nonuniqueness theorem. Other information in \eqref{obs} might encode higher interactions. Repeated eigenspaces retain the basis-free statement of Theorem~\ref{main}, not coordinate recovery for a chosen eigenbasis. Even for simple modes we have proved recovery of pair laws, not recovery of the full joint law.

\paragraph{Prior results.} At a finite spectral cutoff, allowing a common scale places the quadratic precision in a diagonal linear concentration model in the sense of Sturmfels and Uhler \cite[Sec.~3]{su}. Proudfoot and Speyer describe the coordinate supports in the closure of the reciprocal linear space \cite[Prop.~5]{ps}. For quadratic evaluations at distinct eigenvalues, every pair is a flat and its two coordinates are unrestricted apart from being nonzero. Thus the finite two-coordinate selector is already present in that geometry. Theorem~\ref{main} concerns a different input: the scalar histogram experiment must determine the limiting random law for the full spectrum.

R\'enyi's projection theorem \cite[Thm.~1]{renyi} identifies a compactly supported planar law from its projections along any infinite set of distinct labelled lines. Lamberg and Ylinen \cite{ly} study planar tomography with unknown angles under asymmetry conditions. Here the available data are laws of projected measures at hidden Gaussian coefficients, not projections labelled by direction; the separate variance controls identify the law up to independent coordinate reflections in Lemma~\ref{sign}.

\section*{Research provenance and AI disclosure}
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}